\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,needspace}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=27mm]{geometry}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\newcommand{\paperkeywords}{Erd\H{o}s\textendash{}Lov\'asz Tihany conjecture,
  chromatic number, vertex partitions, double-critical graphs}
\hypersetup{pdftitle={Counterexamples to the Erd\H{o}s\textendash{}Lov\'asz Tihany Conjecture and Beyond},
  pdfauthor={Jifu Lin, Xiaolan Hu, Xinghui Zhao},
  pdfsubject={Graph coloring and vertex partitions},
  pdfkeywords={\paperkeywords}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\claim}[1]{\par\smallskip\noindent\textbf{Claim #1.}\enspace\ignorespaces}
\newcommand{\step}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}
\newcommand{\Z}{\mathcal Z}
\newcommand{\W}{\mathcal W}
\newcommand{\T}{\mathcal T}
\newcommand{\Pcal}{\mathcal P}
\newcommand{\eps}{\varepsilon}
\newcommand{\sm}{\setminus}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\begin{document}
\begin{center}
  {\LARGE\bfseries Counterexamples to the Erd\H{o}s--Lov\'asz\\[3pt]
   Tihany Conjecture and Beyond\par}
  \vspace{11pt}
  {\large Jifu Lin\textsuperscript{1}\qquad
          Xiaolan Hu\textsuperscript{2,\(\ast\)}\qquad
          Xinghui Zhao\textsuperscript{3}\par}
  \vspace{5pt}
  {\footnotesize\itshape
   \textsuperscript{1}School of Mathematical Sciences, East China Normal University, Shanghai 200241, China\\[1pt]
   \textsuperscript{2}School of Mathematics and Statistics, Central China Normal University, Wuhan 430079, China\\[1pt]
   \textsuperscript{3}School of Mathematical Sciences, South China Normal University, Guangzhou 510631, China\par}
  \vspace{4pt}
  {\footnotesize
   \textsuperscript{1}\href{mailto:jifulin01@163.com}{\nolinkurl{jifulin01@163.com}}\qquad
   \textsuperscript{2}\href{mailto:xlhu@ccnu.edu.cn}{\nolinkurl{xlhu@ccnu.edu.cn}}\qquad
   \textsuperscript{3}\href{mailto:xhzhao@m.scnu.edu.cn}{\nolinkurl{xhzhao@m.scnu.edu.cn}}\\[2pt]
   \textsuperscript{\(\ast\)}Corresponding author.\par}
\end{center}

\begin{abstract}
We show that the Erd\H{o}s--Lov\'asz Tihany conjecture
(Erd\H{o}s Problem~628) fails even when both target chromatic numbers
are arbitrarily large.
For integers $s,t\ge2$, the conjecture asserts that every graph $G$ with
$\omega(G)<\chi(G)=s+t-1$ has a set $X\subseteq V(G)$ such that
$\chi(G[X])\ge s$ and $\chi(G-X)\ge t$.
Okechukwu constructed counterexamples for $s=2$. For every fixed $s\ge2$
and all sufficiently large $t$ depending on $s$, we construct a graph
$G$ with $\omega(G)<\chi(G)=s+t-1$ for which
\[
    \max\bigl\{\chi(G-X) : X\subseteq V(G),\ \chi(G[X])\ge s\bigr\}=t-1.
\]
The same graph rules out every target pair $(r,s+t-r)$ with $2\le r\le s$.
The key is that every set of chromatic number at least $r$ contains
an $r$-clique whose vertices are singleton classes in some optimal
coloring of $G$. Our construction also refutes
the conjecture of Longbrake and Tariq on $K_\ell$-critical graphs
for every fixed $\ell\ge3$ and answers Toft's question on
triangle-critical graphs in the negative.

\medskip
{\raggedright\noindent\textit{Keywords.} \paperkeywords.\par}
\end{abstract}

\section{Introduction}

All graphs are finite and simple. Write $k=\chi(G)$ for the chromatic
number of $G$ and $\omega(G)$ for its clique number. Both are zero for
the empty graph. For $X\subseteq V(G)$ write $G-X=G[V(G)\sm X]$.
An \emph{$(s,t)$-split} is a partition of $V(G)$ into $X$ and its
complement with $\chi(G[X])\ge s$ and $\chi(G-X)\ge t$.

If $k=s+t$, we can split an optimal coloring into $s$ classes on one
side and $t$ on the other. Each side needs all its colors, or we could
improve the coloring of $G$. With one fewer color, $K_{s+t-1}$ has
too few vertices for a split. The Erd\H{o}s--Lov\'asz Tihany conjecture,
recorded by Erd\H{o}s~\cite{Erdos} after the 1966 Tihany colloquium
and listed as Problem~628 in~\cite{Bloom}, asked whether every graph
with $\omega(G)<k=s+t-1$ has an $(s,t)$-split for $s,t\ge2$.

\smallskip
\step{A weak form of the conjecture}
For $s,t\ge2$, every graph with $k=s+t-1$ has a set $X\subseteq V(G)$ with
\begin{equation}\label{weak}
                 \chi(G[X])=s,\qquad \chi(G-X)=t-1.
\end{equation}
No condition on $\omega(G)$ is needed. By symmetry we can also attain
the pair $(s-1,t)$.

For a direct proof, take $X$ to be the union of any $s$ classes in
an optimal coloring. The same argument has a counting form. Let
$P_G(q)$ be the chromatic polynomial, which counts proper colorings
from a palette of $q$ colors. Wiseman~\cite[Theorem~16]{Wiseman}
states the identity
\[
        P_G(x+y)=\sum_{X\subseteq V(G)}P_{G[X]}(x)\,P_{G-X}(y)
\]
and traces its more general dichromatic form to Tutte~\cite[Eq.~(14)]{Tutte}.
For positive integers $x,y$, group the colorings by the set $X$ of
vertices assigned one of the first $x$ colors. For fixed $X$, any
two proper colorings from the respective palettes combine to give
a proper coloring of $G$.

Take $x=s$ and $y=t-1$. Since $P_G(k)>0$ and all summands are
nonnegative, some $X$ satisfies $\chi(G[X])\le s$ and $\chi(G-X)\le t-1$.
Coloring the two sides separately always gives
\begin{equation}\label{loss}
                   k\le\chi(G[X])+\chi(G-X).
\end{equation}
The two upper bounds sum to $k$, so both must be equalities for the
chosen $X$. The conjecture asks whether excluding a $k$-clique lets
us raise the second target by one while keeping the first.

\smallskip
\step{Known cases}
Brown and Jung~\cite{BJ} proved the conjecture for $(2,3)$ and $(3,3)$,
and Stiebitz~\cite{Stiebitz88} for $(3,4)$ and $(3,5)$.
Kostochka and Stiebitz~\cite{KS} proved it for line graphs of multigraphs.
Balogh, Kostochka, Prince and Stiebitz~\cite{BKPS} proved it for
quasi-line graphs and graphs of independence number two.
Song~\cite[Theorem~1.5]{Song} proved it for graphs with no induced
even cycle of length at least four.

For $s=2$, every eligible first side contains an edge. A
$(2,k-1)$-split exists exactly when some edge $uv$ satisfies
$\chi(G-\{u,v\})\ge k-1$, by taking just that edge on the first side.
By~\eqref{loss}, failure is therefore equivalent to saving two colors
on deleting the ends of \emph{every} edge.
A connected graph with this deletion property
is called \emph{double-critical}. In such a graph with $k\ge2$,
deleting any vertex saves a color, as we see by restoring one end
of an incident edge. Thus a noncomplete double-critical graph has
$\omega(G)<k$, since a vertex outside a $k$-clique could be deleted
without saving a color.

Mozhan~\cite{Mozhan} and Stiebitz~\cite{Stiebitz} independently proved
that $K_5$ is the only double-critical graph of chromatic number five.
Okechukwu~\cite[Theorem~1.1]{Oke} constructed noncomplete double-critical
graphs for every sufficiently large $k$. As observed in~\cite{Oke},
these examples contradict the assertion in the abstract of~\cite{DR}
that all double-critical graphs are complete.

Can both targets be arbitrarily large in a counterexample?
The unmarked starting graph and its iterated cones
in \cite[Corollary~8.2]{Oke} admit a split for
\emph{every} pair of targets at least three with sum $k+1$.
The universality theorem in
\cite[Theorem~1.2]{Oke} controls larger deletions within a prescribed
induced subgraph. To rule out a split, one must control every possible
first side in the ambient graph. Even checking all $s$-cliques leaves
a difficulty. For instance, a five-cycle needs three colors and contains
no triangle.

\Needspace{12\baselineskip}
\begin{theorem}\label{main}
For each integer $s\ge2$ there is an integer $k_*(s)\ge 2s$ such that,
for every $k\ge k_*(s)$, some graph $G$ with $\omega(G)<\chi(G)=k$
has the following properties.
\begin{enumerate}
\item Every nonempty $X\subseteq V(G)$ contains a clique of order
      $\min\{s,\chi(G[X])\}$.
\item For each clique $C$ of order at most $s$, there is an optimal
      coloring of $G$ in which $\{v\}$ is a color class for every $v\in C$.
\end{enumerate}
In particular, for every $2\le r\le s$ and every $X\subseteq V(G)$,
\[
           \chi(G[X])\ge r\quad\Longrightarrow\quad \chi(G-X)\le k-r .
\]
Thus $G$ has no $(r,k-r+1)$-split for any $2\le r\le s$.
\end{theorem}

Indeed, choose an $r$-clique in $X$ by the first property and delete
$X$ from the coloring given by the second. This removes at least $r$
colors. Applying~\eqref{weak} to the pair $(r,k-r+1)$ gives a set
attaining the bound. Thus the same graph satisfies
\[
           \max_{\substack{X\subseteq V(G)\\\chi(G[X])\ge r}}
                    \chi(G-X)=k-r\qquad (2\le r\le s).
\]
Taking $k=s+t-1$ shows that the guarantee $t-1$ in~\eqref{weak}
is sharp for each fixed $s\ge2$ and \emph{every} $t\ge k_*(s)-s+1$,
even when $\omega(G)<k$. In particular, no absolute lower bound on
both targets guarantees a split.

\pdfbookmark[2]{Two questions about clique deletion}{questions}
\subsection*{Two questions about clique deletion}

The second property of Theorem~\ref{main} alone, together with the
bounds on $\omega(G)$ and $k$, gives both answers below. For a
clique $C$, having all its vertices in singleton classes in some
optimal coloring is equivalent to
\begin{equation}\label{cliqueloss}
                         \chi(G-C)=k-|C|.
\end{equation}
Indeed, deleting the singletons gives the upper bound and
\eqref{loss} gives the lower bound. Conversely, restore the vertices
of $C$ in distinct fresh colors. The coloring may depend on $C$.
When $s=2$ the first property of Theorem~\ref{main} is automatic,
and double-criticality gives the second. Thus
\cite[Theorem~1.1]{Oke} already allows the choice
$k_*(2)=10\cdot 2^{100}\cdot 3^{95}+1$.

Longbrake and Tariq~\cite[Definition~1.8]{LT} call a graph
\emph{$K_\ell$-critical} if it contains a $K_\ell$, deleting any
vertex lowers its chromatic number by one, and deleting the vertices
of any $K_\ell$ lowers it by $\ell$. They proved completeness for
$k\le2\ell+1$ and conjectured it in general
\cite[Theorem~1.10 and Conjecture~1.9]{LT}.

\pdfbookmark[3]{The conjecture of Longbrake and Tariq}{longbrake-tariq}
\begin{corollary}\label{ltanswer}
For every $s\ge2$ and $k\ge k_*(s)$, the graph $G$ of
Theorem~\ref{main} is noncomplete and simultaneously $K_\ell$-critical
for every $2\le\ell\le s$. Thus Conjecture~1.9 of Longbrake and
Tariq has a negative answer for every fixed $\ell\ge2$.
\end{corollary}
\begin{proof}
For $|C|=1$, \eqref{cliqueloss} gives vertex-criticality. In
particular $G$ is connected, since otherwise a vertex outside a
component of chromatic number $k$ could be deleted without lowering $k$.

We give the common-neighbor argument of \cite[Lemma~2.2]{LT}
in the form needed here. Fix any clique $C$ of order $1\le r\le s$.
Every color class in any optimal coloring of $G-C$ contains a
common neighbor of $C$. Indeed, if a class $A$ did not, restore
the vertices of $C$ in $r$ distinct fresh colors. Each vertex of
$A$ can take the new color of a nonneighbor in $C$. Since $A$ is
stable, these changes are compatible. By~\eqref{cliqueloss} this
would give a coloring of $G$ with only $(k-r)+r-1=k-1$ colors.

Thus every such $C$ has at least $k-r$ distinct common neighbors.
As $k>s$, we can start from one vertex and extend the clique one
vertex at a time to obtain every required order. Equation~\eqref{cliqueloss}
holds for every copy at each order, and $\omega(G)<k$ rules out
completeness.
\end{proof}

Toft asked whether every \emph{triangle-critical} graph is complete
\cite[p.~2]{Pedersen}. In this question the graph must be connected,
have chromatic number at least three, have every edge in a triangle,
and lose three colors on deletion of any triangle. Pedersen proved
completeness for $k\le6$.

\pdfbookmark[3]{Toft's question}{toft}
\begin{corollary}\label{toftanswer}
For every $s\ge3$ and $k\ge k_*(s)$, the same graph $G$ is
triangle-critical in Toft's sense. In particular, Toft's question
has a negative answer for every sufficiently large chromatic number.
\end{corollary}
\begin{proof}
The graph is connected and noncomplete by Corollary~\ref{ltanswer}
and its proof. Applying the common-neighbor argument to the ends
of any edge puts that edge in at least $k-2$ distinct triangles.
Each triangle is induced, and \eqref{cliqueloss} with $|C|=3$
gives the required drop. The threshold in our construction exceeds
$2s+1$, outside the small cases above.
\end{proof}

\subsection*{Proof idea}

We build many colorings, following the approach of
\cite[Sections~5 and~6]{Oke}. Each coloring has a designated set of
singleton classes. We define the graph by making two vertices
nonadjacent when they can share one of the other classes.
Three issues arise.

First, we want to handle sets such as the five-cycle above. We arrange
that the incidence graph of the possible classes has large girth.
On a set containing no $s$-clique this incidence graph is a forest,
and a greedy coloring uses exactly the clique number.

Second, the designated singletons must form cliques, and these cliques
must cover every $s$-clique. Discarding an unsuitable coloring may
itself create new edges. We encode a coloring by a word and require
short certificates for the edges among its singletons. A failed check
on a word supplies one kind of certificate. This lets us account for
the edges created by discarding words.

Finally, combining classes from different colorings might save colors.
We use random permutations to show that any coloring with few colors
must draw almost all its nonsingleton classes from one prescribed
family. Each missing class in that family leaves many vertices
adjacent to all the designated singletons. Counting these vertices
gives the exact lower bound.

\section{From prescribed color classes to the theorem}\label{sec:reduction}

We first give the graph rule and isolate the two counting statements
needed for optimality. This lets us prove the theorem before giving
the construction.

\subsection{Rows, chambers and slots}

Write $[n]=\{1,\ldots,n\}$. The vertex set is $[N]\times\Z$, where
$|\Z|=M$. We call $\{i\}\times\Z$ row $i$. Each prescribed coloring,
called a \emph{phase} $\theta$, starts with bijections
$f_{i\theta}\colon\Z\to\Z$. Its $M$ \emph{chambers} are
\[
          C_{\theta,z}=\{(i,f_{i\theta}(z)):i\in[N]\},
                       \qquad z\in\Z .
\]
We call $z$ the name of the chamber and $f_{i\theta}(z)$ the label
in row $i$. The chambers of one phase partition the vertices.
In incidence graphs, chambers and slots are indexed objects.
For example, a chamber node is the pair $(\theta,z)$ and its
neighbors are the vertices of $C_{\theta,z}$.

In each phase at most $s$ rows are \emph{tested}. Each remaining row
is assigned to one of $L$ groups, the same in every chamber. Its
vertices are the \emph{anchors} of that group. A tested vertex has a
list of groups whose colors it may use. In a chamber the lists of
different tested vertices are disjoint. A tested vertex with empty
list is \emph{special}. Write $S_\theta$ for the set of all special
vertices in phase $\theta$.

For each $g\in[L]$, the \emph{slot} $(\theta,z,g)$ consists of the
anchors of group $g$ in $C_{\theta,z}$ together with the tested vertex
listing $g$, if there is one. Thus a tested vertex may belong to
several slots. We put an edge between distinct vertices if and only
if no slot contains both. In particular, every row is a clique.
When all groups have anchors and $|S_\theta|=R$, phase $\theta$
gives a coloring with
\begin{equation}\label{colors}
                           k=LM+R
\end{equation}
colors. Use one color per slot, let each nonspecial tested vertex
choose one of its listed colors in its chamber, and give each special
vertex a fresh color.

\Needspace{6\baselineskip}
\begin{lemma}\label{forest}
Suppose the bipartite incidence graph between vertices and chambers
has girth greater than $4s$. Then every stable set of size at least
two lies in a unique slot. Also, if $G[X]$ contains no $K_s$, then
$\chi(G[X])=\omega(G[X])$.
\end{lemma}
\begin{proof}
The incidence graph between vertices and slots also has girth greater
than $4s$. Within one chamber it is a forest, since each anchor lies
in just one slot and each slot contains at most one tested vertex.
In a simple cycle using several chambers, compress every maximal cyclic run of
slots from one chamber to a two-edge path through that chamber.
This gives a closed walk without immediate reversals. Consecutive
runs use different chambers and the two ends of each run are
distinct. A shortest nonempty closed subwalk is therefore a cycle,
of length at most that of the original cycle. This proves the
girth assertion for slots.

A stable pair now lies in a unique slot, by the absence of $4$-cycles.
A third vertex nonadjacent to both must lie in that slot, since three
different slots would give a $6$-cycle.

Restrict the vertex side of the slot incidence graph to $X$. If
there is a cycle, take a shortest one, of length $2q$, and write
$v_1,\ldots,v_q$ for its vertices on the $X$-side in cyclic order.
Two nonconsecutive $v_i,v_j$ cannot share a slot. A shared slot on
the cycle would give a chord. A shared slot off the cycle, together
with the shorter arc, would give a cycle of length at most
$q+2<2q$, since $q>2s\ge4$. Hence $v_1,v_3,\ldots,v_{2s-1}$
are pairwise adjacent in $G$. The restriction is therefore a
forest when $G[X]$ has no $K_s$.

Discard slots meeting $X$ in at most one vertex. If $X$ is nonempty,
some $v\in X$ has degree at most one in the remaining forest,
since every remaining slot node has degree at least two.
The set consisting of $v$ and all its nonneighbors in $X$ is stable,
since they lie in its sole remaining slot if it has one. Give this
set one color and continue by induction on $|X|$. Every clique
left over extends by $v$, so we use at most $\omega(G[X])$ colors.
\end{proof}

\subsection{Two requirements for optimality}

In each phase $\theta$ and group $g$, we designate a set
$\W_{\theta,g}$ of at least two anchor rows of that group.
We require every vertex in these rows to be adjacent to every
vertex of $S_\theta$. The \emph{witnesses} of slot $(\theta,z,g)$
are the vertices $(i,f_{i\theta}(z))$ with $i\in\W_{\theta,g}$.
A collection of slots covers their union. We count distinct indices
in a collection, and a covered vertex is counted just once.

\begin{proposition}\label{construction}
For each $s\ge2$ there exist data as above with $P\ge1$ phases,
$M>s(P+1)$ and $k=LM+R\ge2s$. The chamber incidence graph has
girth greater than $4s$. Every $S_\theta$ is a clique of size $R$,
and every $s$-clique is contained in some $S_\theta$.
The witness rows satisfy the adjacency requirement above.
For some real $Q\ge1$ the following statements hold.
\begin{enumerate}
\item[\textup{(i)}] \emph{Concentration in one phase.}
If at most $k$ slots cover all but at most $k$ vertices, the
collection contains all but at most $Q$ slots of some phase.
\item[\textup{(ii)}] \emph{Cost of missing slots.}
Given $d$ slots of one phase $\theta$, where $1\le d\le Q$,
any collection of at most $d$ chambers from other phases leaves
more than $d$ witnesses of these slots uncovered.
\end{enumerate}
\end{proposition}

\Needspace{7\baselineskip}
\begin{proof}[Proof of Theorem~\ref{main} from Proposition~\ref{construction}]
Fix the data in the proposition.
\claim{1}
Suppose an optimal coloring uses fewer than $k$ colors. By
Lemma~\ref{forest} each nonsingleton class lies in a unique slot.
These occupied slots are distinct, since two classes in the same
slot could be merged. They satisfy the hypothesis of~\textup{(i)},
since only singletons can be outside their union. Choose the phase
$\theta$ given by~\textup{(i)} and let $d\le Q$ of its slots be missing.

The $LM-d$ occupied slots of $\theta$ account for that many classes.
The clique $S_\theta$ accounts for $R$ further classes, since its
vertices lie in no slot of $\theta$. These two counts already give
$LM-d+R=k-d$ classes. Thus $d>0$ and at most $d-1$ classes remain.
The witnesses of the missing slots belong to none of
the classes already counted. Each is an anchor in just its missing
slot in $\theta$, and each is adjacent to all of $S_\theta$.
Every remaining nonsingleton class lies in a chamber of another
phase. Cover these classes by one such chamber each. By~\textup{(ii)}
more than $d$ witnesses lie outside these chambers and would need
distinct singleton classes. This is impossible. Together with~\eqref{colors}
this proves $\chi(G)=k$.

\claim{2}
If $G[X]$ contains a $K_s$, the first property is immediate.
Otherwise Lemma~\ref{forest} gives $\chi(G[X])=\omega(G[X])<s$.
For the second property, extend
any smaller clique to an $s$-clique using one fixed row. A vertex
outside the row lies in just one chamber per phase, so it excludes
at most $P$ candidates in the row. A vertex in the row excludes
only itself. Thus $M>s(P+1)$ suffices at each step.
The extended clique lies in some $S_\theta$, so its vertices are
singletons in the optimal coloring of that phase.

A $k$-clique would meet every class of every optimal coloring. Since
each vertex is a singleton in some optimum, the clique would contain
every vertex. Yet two witnesses in one slot are nonadjacent. Hence
$\omega(G)<k$.

\claim{3}
We may take this value of $k$ as $k_*(s)$. Adjoin any number of
pairwise adjacent universal vertices. On an induced subgraph with
old part $Y$ and $a$ new vertices the clique and chromatic numbers
are $\omega(G[Y])+a$ and $\chi(G[Y])+a$, respectively. In particular
\[
 \omega(G[Y])+a\ \ge\ \min\{s,\chi(G[Y])\}+a
                  \ \ge\ \min\{s,\chi(G[Y])+a\}.
\]
This also covers $Y=\varnothing$. The strict inequality for the
whole graph is preserved.
For the second property, apply it to the old part of the given clique
and use a fresh color for each new vertex. If the old part is empty,
any optimal coloring of the original graph will do.
\end{proof}

One can specify a starting graph by finite search. Take $Q$ integral
by rounding down, label all sets by consecutive integers, and
enumerate the data of Proposition~\ref{construction} by encoding
length, breaking ties lexicographically. All conditions are finite
checks, so the first successful tables specify a value of $k_*(s)$.

We prove Proposition~\ref{construction} in the rest of the paper.
Section~\ref{sec:chambers} constructs candidate chambers.
Sections~\ref{sec:rows} and~\ref{sec:cert} define their slots and
select the phases. Section~\ref{sec:count} proves the two counting
statements.

\section{Chambers with large incidence girth}\label{sec:chambers}

Each word will specify a candidate phase. The chamber maps must
exclude short cycles before any words are discarded. When two
vertices share a chamber, a few coordinates of their labels must
also determine any requested entry of its word.

\subsection{Encoding the words}

Fix $s\ge2$. We first choose a sufficiently large power of four $h$
depending only on $s$. Then $N=2^m$ tends to infinity with $m$ a
power of two. All logarithms are to base two. Constants in asymptotic
bounds may depend on $s,h$. In $O_s(\cdot)$ the implicit constant
depends only on $s$. All requirements on $h$ will depend only on
$s$, including~\eqref{small} below. We take $h$ fixed before letting
$m$ grow. In particular we may use $N\ge16sh$.

A word $\theta$ consists of $K=h^2$ symbols from $\F_N$. Put these in
the first $h$ rows and columns of a square of side $16sh$. Extend
the square by evaluating the unique bivariate polynomial of degree
less than $h$ in each variable on a grid of distinct field elements
in each direction. Equivalently, extend first along rows and then
along columns by interpolation. An array has this form exactly when
every row and column is the evaluation of a polynomial of degree
less than $h$. Indeed, the first $h$ entries determine each line,
so these conditions determine the array from its initial square.

Use three copies of each cell, and write $E_\theta(u)$ for the
symbol at position $u$ among the $\ell=3(16sh)^2$ positions.
The copies will let us ignore any two positions. For distinct words,
\begin{equation}\label{distance}
       |\{u:E_\theta(u)=E_\tau(u)\}|\le \ell/(8s)
                         \qquad(\theta\ne\tau).
\end{equation}
In fact, a nonzero coefficient of the difference polynomial, viewed
as a polynomial in the column variable, vanishes on at most $h-1$
rows. Each other row has at most $h-1$ zeros. Thus the fraction
of agreement is at most $2(h-1)/(16sh)<1/(8s)$, unchanged by
triplication.

\subsection{Shifts that exclude short cycles}

We need a finite group $H$ with an element $u_{i,v}$ for each
$(i,v)\in[N]\times\F_N$. No product of length between $1$ and $4s$
with consecutive indices different should equal the identity, even
if some factors are inverted. The following construction also gives
a convenient bit representation.

Use $2$ by $2$ matrices over $\F_{N^2}[t]/(t^{4s+1})$, so that
multiplication discards terms of degree above $4s$. Take
\[
 H=\left\{I_2+\sum_{j=1}^{4s} A_jt^j:
                    A_j\in\F_{N^2}^{\,2\times2}\right\}.
\]
This is a group, since the positive-degree part is nilpotent and the
geometric series for the inverse terminates. There are $4s$ freely
chosen matrices with four entries each, so $|H|=(N^2)^{16s}=N^{32s}$.
Each element uses $\beta=32s$ symbols of $\F_N$, and all bit strings
of length $\beta m$ occur.

Assign the indices $(i,v)$ distinct elements $a$ of $\F_{N^2}$ and let
\[
             u_{i,v}=I_2+t B_a,\qquad
             B_a=\begin{pmatrix}1\\a\end{pmatrix}
                       \begin{pmatrix}a&1\end{pmatrix}.
\]
Since $B_a^2=0$ in characteristic two, each shift is its own inverse.
In a product of $q\le4s$ shifts the coefficient of $t^q$ is
\[
 B_{a_1}\cdots B_{a_q}
   =\begin{pmatrix}1\\a_1\end{pmatrix}
     \biggl(\prod_{j=1}^{q-1}(a_j+a_{j+1})\biggr)
     \begin{pmatrix}a_q&1\end{pmatrix}.
\]
It is nonzero when consecutive indices differ, and $t^q$ survives
the truncation. In particular, for $i\ne j$ the products
$u_{i,v}^{-1}u_{j,v}$ distinguish the symbols $v$. A collision
for $v\ne v'$ would give
$u_{i,v}^{-1}u_{j,v}u_{j,v'}^{-1}u_{i,v'}=I_2$,
a forbidden product of length four.

\subsection{A small part of each label is free}

Chamber names and vertex labels both belong to
\[
                \Z=H^\ell,\qquad D=\beta\ell,\qquad M=|\Z|=N^D.
\]
Split the $\beta m$ bits of each coordinate into consecutive strings
of $B=h^3$ bits. Since $B$ and $m$ are powers of two, $B$ divides
$m$ for large $m$. We call the
$p=Dm/B$ string positions \emph{directions}. A \emph{block} in
direction $\alpha$ consists of the $b=2^B$ points of $\Z$ obtained by
varying just string $\alpha$. The choice of $B$ will matter only in
Section~\ref{sec:count}.

Row $i$ has one free direction $\alpha_i$, chosen in Section~\ref{sec:rows}.
Write $e_i$ for the coordinate of $H^\ell$ containing it. For
$x=f_{i\theta}(z)$ we set
\begin{equation}\label{shift}
                 x_u=z_u u_{i,E_\theta(u)}\qquad(u\ne e_i).
\end{equation}
In coordinate $e_i$ copy all bits of $z_{e_i}$ except the free string.
On that string add a $B$-bit shift by bitwise exclusive or, denoted
by $\oplus$. The shift depends on $\theta$ and on a parameter
$\rho_i(x)$, called the \emph{seed}, constant on each label block in
direction $\alpha_i$. The other bits already determine the image block.
Thus the map sends name blocks bijectively to label blocks and is a
bijection within each block. The correspondence of blocks is
independent of the seeds.

\begin{lemma}\label{girth}
For any choices of the free shifts as above, the incidence graph of the
chambers of all $N^K$ words has girth greater than $4s$.
\end{lemma}
\begin{proof}
In a cycle of length $2q\le4s$, consecutive chambers have different
words, since the chambers of one word partition the vertices.
Consecutive graph vertices have different rows, since a chamber
meets each row once. Exclude
the at most $q$ free coordinates of these rows and the positions
where any two consecutive words agree. By~\eqref{distance} this
excludes at most $q+q\ell/(8s)<\ell$ positions. In a remaining
position $u$, let $(\theta_j,z_j)$ be the chambers in cyclic order
and $i_j$ the row shared by chambers $j$ and $j+1$. Set
$v_j=E_{\theta_j}(u)$. At the shared vertex, \eqref{shift} gives
\[
   (z_{j+1})_u=(z_j)_u\,u_{i_j,v_j}u_{i_j,v_{j+1}}^{-1}.
\]
Multiplying the right-hand factors in cyclic order and cancelling
the starting name on the left gives a product of $2q$ shifts equal
to the identity. Consecutive indices differ in the row
at each chamber and in the symbol at each vertex, a contradiction.
\end{proof}

\subsection{Random shifts with short descriptions}

We will compare slots from different words in a common label block.
We need a lower bound for the probability of each possible relative
shift and an upper bound for small sets of shifts. We also need to
compute each shift by reading few symbols, since a word will have
to certify facts about other words.

\begin{lemma}\label{seed}
There are functions $\sigma_\rho$ from words to $\{0,1\}^B$, indexed
by $m^2$ seeds. Each is an $\oplus$-sum of $h$ functions of individual
array symbols. For a uniform seed $\rho$ and distinct words
$\theta,\tau$ put $\Delta=\sigma_\rho(\theta)\oplus\sigma_\rho(\tau)$. Then
for every $v\in\{0,1\}^B$ and $U\subseteq\{0,1\}^B$,
\begin{equation}\label{shiftlaw}
        \Pr(\Delta=v)\ge\frac{1}{2b},\qquad
        \Pr(\Delta\in U)\le \frac{2|U|}{b}+2^{-h}.
\end{equation}
\end{lemma}
\begin{proof}
For each seed independently, sample $h$ array positions uniformly
with replacement. At each sampled position use an independent
uniform random function from $\F_N$ to $\{0,1\}^B$ and add the $h$
outputs. For a fixed pair of distinct words, the probability that all
sampled symbols agree is at most $(8s)^{-h}$ by~\eqref{distance}.
Otherwise, conditional on the positions, the difference is uniform,
since at least one function is evaluated on different inputs.

By Hoeffding's inequality~\cite{Hoe}, the probability that the
frequency of any specified difference for this pair deviates from
its mean by more than $1/(4b)$ is at most
$2\exp(-m^2/(8b^2))$. There are at most $bN^{2K}$ choices of the
difference and the pair. Since $b,K$ are fixed as $m$ grows, we
can fix tables with all frequencies within this error. The mean
for each value is at least $(1-2^{-h})/b$. For a set $U$ the mean
is at most $|U|/b+2^{-h}$, and the errors sum to at most $|U|/(4b)$.
This gives~\eqref{shiftlaw}.
\end{proof}

Use $\sigma_{\rho_i(x)}(\theta)$ as the shift on the free string.
It remains to assign the seeds. We want exact counts after fixing
some coordinates of a label, with independence between disjoint
batches of blocks. We will fix $c=h^{3/2}$ coordinates of a label at a time.
This number grows faster than the $O_s(h)$ coordinates needed
for the checks in Section~\ref{sec:cert}, yet $c=o(h^2)$ as $h$
grows.

Identify the seeds with strings of $2\log m$ bits. In each row
choose $c+1$ coordinates other than $e_i$ and mark $2\log m$ bits
in each. Partition the labels into \emph{batches} by fixing all
bits except the marked strings and the free string. Choose an
independent uniform seed for each batch in each row. Set $\rho_i(x)$
equal to this seed plus the $c+1$ marked strings of $x$ under $\oplus$.
All labels in a block receive the same seed, and this seed is
uniform. Seeds in the same batch may be dependent. A batch has size
\begin{equation}\label{batch}
                 F=b(m^2)^{c+1}=(\log N)^{O_{s,h}(1)} .
\end{equation}
After any $c$ coordinates have been fixed, every seed occurs equally
often, for every outcome. At least one marked string is still free.
Hold all other bits fixed and vary this string. The batch does
not change, and its labels run through the $m^2$ seeds exactly once.

A \emph{cylinder} specifies a row, the values of $c$ distinct label
coordinates and the seed in that row. Every cylinder therefore has
size $M/(N^{\beta c}m^2)$. Our special sets will be disjoint unions
of $s$ cylinders, so that
\begin{equation}\label{R}
                         R=\frac{sM}{N^{\beta c}m^2}.
\end{equation}
In particular $R$ is an integer independent of the random outcome.
In what follows we fix the functions of Lemma~\ref{seed} first.
The independent batch seeds can be sampled last. For a specified
row and output block, $\rho_i$ there is uniform, so~\eqref{shiftlaw}
applies when two words send names into that block.

\section{Lists of colors and witness rows}\label{sec:rows}

The first part of a word describes $s$ cylinders, possibly with
several in one row. For now assume that the description is valid and
that cylinders in the same row have different seeds or disagree
on a shared coordinate. Let $I$ be the set of rows mentioned.
These are the tested rows. We must make the union of the cylinders
exactly $S_\theta$ and protect its adjacency to the witnesses
even when other words are used.

\subsection{Testing one group at a time}

A group will be available to a tested vertex when it fails a
specified test. We keep the number of possible tests small so
that many rows can witness each one. Set
\[
       \eps=\frac{1}{1000s},\qquad
       a=\lceil 2s^2\beta/\eps\rceil,\qquad J=ac+1.
\]
Split the $\beta m$ bits of each coordinate into $a$ fixed pieces
of nearly equal length, differing by at most one bit. Membership
in a cylinder in its row is a conjunction of $J$ equalities,
one for each specified piece and one for the seed.

A test is a disjunction of at most $s$ such equalities, or the
constant true test. Regard it as a list of comparisons on a label
and a seed, with arbitrary positions and values. The set $\T$ of
tests is fixed independently of the random seeds. For large $N$,
\begin{equation}\label{testcount}
       |\T|\le O_s(1)\bigl(1+\ell a\,2^{\lceil\beta m/a\rceil}
                                   +m^2\bigr)^s\le N^{\eps/s}.
\end{equation}
Indeed $s\beta/a\le\eps/(2s)$ and the other factors grow at most
as powers of $\log N$.

Reserve $J^s$ groups for each of the $s$ possible ranks of a row in
the increasing list of $I$. We will also use spare groups. For
$i\in I$ and a group $g$ reserved for its rank, index $g$ by a tuple
$(j_1,\ldots,j_s)\in[J]^s$. Define $T_{ig}$ to be the disjunction
of equality $j_\nu$ from cylinder $\nu$ over all $\nu$ in row $i$.
For every other group, including each spare group, put
$T_{ig}=\mathrm{true}$. The list of $(i,x)$ consists of the groups
whose tests are false at $(x,\rho_i(x))$.

Thus the lists of different tested rows are disjoint. A vertex in
a specified cylinder passes every test. For a vertex outside all
its row's cylinders, choose one failed equality from each of them.
The resulting tuple, padded arbitrarily, gives an available group.
This proves the required description of $S_\theta$.

\subsection{Initial groups}

We start with a group assignment that will force an efficient
coloring to concentrate in one phase. We will change it in a small
fraction of the rows to provide witnesses. Set
\[
       d_0=\lceil(s+2)/\eps\rceil,\qquad
       L=sJ^s+(2s+1)(d_0+1).
\]
Partition the groups into $2s+1$ palettes, each with $d_0+1$ spare
groups, distributing the reserved groups arbitrarily. The
\emph{support} of a row is the set of palettes of its possible
initial groups.

Half of the rows are \emph{static}. Distribute them as evenly as
possible over pairs $(g,\alpha_i)\in[L]\times[p]$. Their initial
group $g$ is independent of the word. The other rows are
\emph{mixed}. Distribute them as evenly as possible over ordered
pairs of distinct groups and one of the $Km$ bits of the word.
Use the first group when the bit is zero and the second when it is
one. Give these rows any free direction, say the first.

Since $p,Km=O(\log N)$, every type above occurs in
$\Omega(N/\log N)$ rows. In particular, for any two different words
and distinct groups $g,g'$, $\Omega(N/\log N)$ mixed rows
use $g'$ in the first word and $g$ in the second, by choosing a bit
where the words differ and the order of $g,g'$ accordingly.
The supports, which involve at most two palettes per row, are
always defined from the initial groups, even after reassignment.

\subsection{Making adjacency hold across phases}

Place arrows on pairs of rows with disjoint supports, at most one
arrow on each unordered pair. Each arrow $i\to j$ carries a test
$T$. Call two rows \emph{linked} if there is an arrow in either
direction. The arrows will enforce a condition across all phases. For every
arrow $i\to j$ carrying $T$ we require
\begin{equation}\label{arrows}
 T(x,\rho_i(x))=\mathrm{true}
 \quad\Longrightarrow\quad (i,x)\text{ is adjacent to all of row }j.
\end{equation}

\begin{lemma}\label{lists}
One can choose arrows of maximum total degree at most
$2N^{1-8\eps}$ with the following property. For each nonempty
$I\subseteq[N]$ of size at most $s$, there are lists
$\W(I,g,\mathbf T)$ indexed by $g\in[L]$ and $\mathbf T\in\T^I$.
For this $I$ they satisfy the following conditions.
\begin{enumerate}
\item The lists are disjoint and use static rows from a single
palette outside all supports of rows in $I$. Each list has
$\lceil N^\eps\rceil$ rows in each direction.
\item Every listed $j\in\W(I,g,\mathbf T)$ has an incoming arrow
from each $i\in I$ carrying $\mathbf T_i$.
\item Each row outside $I$ is linked to at most $d_0$ rows in the
union of the lists.
\end{enumerate}
\end{lemma}
\begin{proof}
Independently for each eligible pair place an arrow with probability
$N^{-8\eps}$, choosing its direction and test uniformly. The
binomial upper tail bound and a union bound give the degree bound
with probability tending to one.

\claim{1}
For fixed $I$, choose one initial group in a palette missed by the
at most $2s$ supported palettes. Within its static rows, for each
direction and tuple of tests, the expected number receiving all the
required arrows is at least
\[
 \Omega(N/\log N)
       \left(\frac{N^{-8\eps}}{2|\T|}\right)^{|I|}
                       > N^{9/10}
\]
for large $N$, by~\eqref{testcount}, since
$1-8s\eps-\eps>9/10$. The indicators for different
candidate rows are independent. By the binomial lower tail bound,
simultaneously for the polynomially many choices there are at least
$N^{4/5}$ candidates with probability tending to one. For this $I$
the total demand is at most
\[
        L|\T|^s p\lceil N^\eps\rceil\le N^{3\eps}.
\]
So a fixed greedy order gives disjoint lists using only arrows
incident with $I$.

\claim{2}
For this $I$ expose only the pairs incident with $I$, before
imposing any degree condition or any event for other choices of
$I$. When the greedy choice succeeds, the union of its lists is
now fixed and the remaining pairs are still independent. For
a fixed row outside $I$, a union bound over sets of $d_0$ possible
neighbors bounds the probability of at least $d_0$ links to the
union by
\[
    \binom{\lfloor N^{3\eps}\rfloor}{d_0}N^{-8\eps d_0}
       \le (N^{3\eps}N^{-8\eps})^{d_0}\le N^{-5(s+2)}.
\]
Sum over the row and $I$,
then combine this bound with the degree and candidate bounds.
\end{proof}

Fix the arrows and lists. In the word under consideration designate
\[
              \W_{\theta,g}=\W(I,g,(T_{ig})_{i\in I})
\]
as the witness rows for group $g$ and assign them to $g$, even
when $g$ lies outside their initial support. There are no links
between designated rows, since they share an initial palette.
Each other untested row linked to a tested or designated row takes
the first spare group in its support that avoids the groups of its
designated neighbors. There is a choice by Lemma~\ref{lists}.
All other untested rows keep their initial group. In each word the
number of rows tested or reassigned is at most
\begin{equation}\label{exceptions}
         (s+N^{3\eps})(1+2N^{1-8\eps})=O(N^{1-5\eps}).
\end{equation}

\Needspace{8\baselineskip}
\begin{lemma}\label{adj}
For any selection of phases with valid cylinder descriptions,
\eqref{arrows} holds. In particular every witness row is complete
to the special set of its phase.
\end{lemma}
\begin{proof}
For an arrow $i\to j$ carrying $T$, fix $x$ passing $T$ in row $i$
and any label in row $j$. If the vertices have no common chamber
they are adjacent by definition. Otherwise check each common chamber.
Two untested linked rows have different groups. Indeed, if neither
is designated their supports are disjoint, and if one is designated
the other avoids its group. Two tested vertices share no slot.
If only $j$ is tested, row $i$ cannot be designated, since that
would require the opposite arrow. It uses a spare group, which $j$
cannot list. If only $i$ is tested, row $j$ either uses a spare
group or is designated for a group $g$. In the latter case the
arrow carries $T_{ig}$, so passing the test forbids $g$.

This verifies~\eqref{arrows} in every phase. A special vertex
passes all tests on the arrows to the designated rows of its own
phase, giving the last assertion.
\end{proof}

\section{Which words give phases?}\label{sec:cert}

We now arrange that every special set is a clique and that the
special sets cover all $s$-cliques. The main issue is the dependence
between these two requirements. A word must justify every edge
between its cylinders, yet some edges exist precisely because another
word fails a check. We first show how little information is needed
about that other word. We then specify the checks by a finite list
of equations.

\subsection{Reading the only possible word}

Fix vertices $(i,x),(j,y)$ with $i\ne j$. Call a position $u$
available if $u\notin\{e_i,e_j\}$. If the vertices share a chamber
of a word $\tau$, then~\eqref{shift} gives
\begin{equation}\label{read}
           x_u^{-1}y_u=u_{i,v}^{-1}u_{j,v},\qquad v=E_\tau(u)
                        \quad(u\text{ available}).
\end{equation}
Each available position gives one symbol or fails, since the
products on the right are distinct. For each cell use the first
available copy as its representative. There is always one.

There are three ways these readings can rule out every word.
A reading can fail, two available copies can disagree, or a
line of representative symbols can fail the polynomial condition.
In the last case it suffices to specify the
line and one entry inconsistent with interpolation from its first
$h$ entries. Each failure is therefore witnessed by at most $h+1$
coordinates of each label.

If all readings succeed, available copies agree and all lines pass, the
initial square gives the unique possible word $\tau$. To read
any one entry of $\tau$,
we need just the two label coordinates at the representative of
that cell. To decide whether the vertices share a chamber of
$\tau$, it remains to compare $f_{i\tau}^{-1}(x)$ and
$f_{j\tau}^{-1}(y)$ at $e_i,e_j$, counting the coordinate only once
if $e_i=e_j$. At all other coordinates, \eqref{read} already gives
$x_u u_{i,v}^{-1}=y_u u_{j,v}^{-1}$. For a row in which the
coordinate is not free, multiply on the right by the inverse
shift. At a free coordinate,
undo the addition on the free string using the seed of the label
and the $h$ symbols from Lemma~\ref{seed}. Even if a sampled position
is unavailable, its cell's representative gives its symbol. The
comparisons need $O(h)$ coordinates and the two seeds.

\Needspace{10\baselineskip}
\begin{lemma}\label{access}
Given a word with a valid cylinder description, one can decide
whether two vertices in one of its chambers share a slot by
reading $O_s(1)$ word entries and $O_s(1)$ label coordinates,
in addition to the two seeds. The same bounds hold for the number
of operations if a lookup in a fixed table with $O_s(1)$ arguments
counts as one operation. Here each argument and output is a single
field element.
\end{lemma}
\begin{proof}
Read the $s$ row indices to obtain $I$. A specified test $T_{ig}$
uses at most one equality from each cylinder in row $i$. The tuple
for $g$ gives the addresses of these fields directly. Each coordinate
value uses $\beta$ entries. A test itself fits in one entry
by~\eqref{testcount}.

For an untested row $j$, the lists in Lemma~\ref{lists} are fixed
once $I$ is known. A table indexed by $I,j$ gives, one field
at a time, the index
$(g,\mathbf T)$ of its possible list, if any, and the list indices
of the at most $d_0$ rows in the union linked to $j$. For each
index compare $\mathbf T$ with the prescribed tuple for $g$.
These comparisons decide all relevant designations. The link to
$I$ and the first permitted spare group are also determined by
fixed tables. The initial group needs at most one additional word
entry. Here $d_0$ depends only on $s$. The bound on linked rows
applies to the union of \emph{all} the lists for $I$. This lets us
find the designated neighbors without scanning the $L$ groups.

It remains to compare the groups of two anchors or to apply the
test for one anchor's group to the tested vertex. Two tested
vertices share no slot. None of these steps checks whether the
word was selected as a phase.
\end{proof}

\subsection{Certifying a failed check}

We record an elementary device for checking a calculation written
inside a word. The word stores its intermediate answers. To show
that a recorded answer is wrong it suffices to read that answer
and the inputs for that one step. We need this observation even
when the step itself concerns another word.

Identify the alphabet with the integers from $0$ to $N-1$ by their
bit strings. A term is a constant or an entry of the current word
$w$ at a fixed address. Set $w_j=0$ outside $[K]$. For terms
$t_j$ we allow the equations
\begin{equation}\label{eqtypes}
        t_0=U(t_1,\ldots,t_q),\qquad
        t_0=w_{t_1},\qquad
        t_0=\mathsf{Desc}(t_1,t_2).
\end{equation}
Here $q$ depends only on $s$. In the first form $t_1$ selects an
ordinary operation. The table $U$ includes field and address
arithmetic, comparisons, bit extraction, selection by a bit and
the fixed tables for the chamber maps and groups. It is independent
of the list of equations. Pad argument lists to length $q$ and use
one equation per output entry.
We impose a predicate by setting $t_0=1$ for its indicator.
The second form reads a word entry at a computed address.

The last table describes the list of equations. Its arguments are
an equation number and a field number. The fields give the type and,
for each term, a tag for constant or address and the corresponding
value or address. Give nonexistent equations type zero. All functions
use fixed defaults on malformed arguments.

\Needspace{7\baselineskip}
\begin{lemma}\label{failed}
Given an equation number and access to entries of a second word
$\tau$, one can check that the equation exists and fails on $\tau$
using $O_s(1)$ equations of the forms~\eqref{eqtypes} and $O_s(1)$
requests for entries of $\tau$. This also holds when the list
includes the equations implementing this check.
\end{lemma}
\begin{proof}
Read the description with $\mathsf{Desc}$ and require nonzero type.
For each term take its constant value or request the indicated entry
of $\tau$. Call the resulting values $v_0,\ldots,v_q$, using zeros
for padding. According to the type, require $v_0$ to differ from the
corresponding expression among
\[
          U(v_1,\ldots,v_q),\qquad \tau_{v_1},\qquad
          \mathsf{Desc}(v_1,v_2),
\]
where out-of-range word reads return zero. The middle case uses one
further request. Thus at most $q+2$ entries of $\tau$ are needed.
In the first case the selector $v_1$ is itself an input, so this
takes just one application of $U$. Testing a proposed failure
requires the values recorded in $\tau$, even if some of them are
wrong. It never requires checking how those values were obtained.

To define the table, first write the list with $\mathsf{Desc}$ as a
formal function symbol. This fixes every equation's type, constants
and addresses, including those of the calls to $\mathsf{Desc}$.
Now fill the table with these descriptions. Its entries contain
no computed answers. For example, to check a failed lookup of
$\mathsf{Desc}$ we compare the supplied answer with a field of the
fixed description, without evaluating the equation described there.
\end{proof}

\subsection{The equations for one phase}

Use a fixed layout for the word, with separate fields for the
cylinders, the certificate choices and the intermediate results.
The first two parts are inputs. Each of the $s$ cylinders gives a row,
a seed and an increasing list of $c$ coordinate indices with their
values. Encode rows by a bijection with $\F_N$. Check the ranges
of the seeds and indices and the strict increase of each list.
For each pair in the same row, require different seeds or two
in-range list positions with the same coordinate index and
different values.

For each pair in distinct rows the input also specifies one of the
following \emph{edge certificates} and the choices it calls for.
We require its check to succeed.
\begin{enumerate}
\item An available reading in~\eqref{read} fails, two available
copies disagree, or a specified line fails at a specified entry.
\item The two inverse images differ at one of $e_i,e_j$.
\item A specified equation fails on the possible word $\tau$,
as checked by Lemma~\ref{failed}.
\item The chamber rule of Lemma~\ref{access} gives no common slot.
\end{enumerate}
In checks 2--4, read only the symbols requested, using the
representatives in~\eqref{read}. We are testing a necessary condition
for a common slot. If there is such a slot, all these readings must
be the actual symbols of its word. Thus we need no preliminary
verification of the entire array.

\step{Reading labels}
For each requested label coordinate, supply a position in the
appropriate cylinder list. Check its range, read the index and value
there, and require the index to be the one requested. The seeds
are already given. In particular, a request for $\tau_j$ with
$j\in[K]$ uses the representative of cell $j$ of the initial square.
It reads that coordinate in both lists and obtains the symbol
from~\eqref{read}. This applies even when $j$ indexes an intermediate
result of $\tau$ or is itself obtained by a previous request.

\step{Validity of a check}
Check the certificate type and all indices used in it, including
lines, positions, copies and equation numbers. A missing coordinate
or an invalid list position invalidates the check. To certify a
failed reading in check~1, both label coordinates must have been
retrieved correctly at an available position and \eqref{read}
must have no solution there. Every other symbol read used by the
chosen check must succeed. For a disagreement of copies, require
two available copies of the same cell. For a failed line test,
use the prescribed representatives for the first $h$ entries and
for the claimed mismatch.

Implement conditional calculations by evaluating branches with
total operations and keeping a validity bit as well as the result.
Require the selected branch to be valid and to give the claimed
conclusion. Unused branches impose no conditions on their proposed
inputs. Computed reads of the current word use only input fields.
For example, first test that a list position is in $[c]$, then
compute the corresponding input address, using address zero on
failure. A default value never makes an invalid access valid.
These validity checks concern the certificate itself. When checking
an equation on $\tau$, we use its recorded operands exactly as
given, including the convention $\tau_j=0$ for $j\notin[K]$.

\step{Size and order of the calculation}
One reading in~\eqref{read} is a table lookup on the two rows and
two $\beta$-entry coordinates, with a failure indicator. Interpolating
one value takes a sum of $h$ symbols with coefficients determined
by the line and position. A free shift takes $h$ symbol readings,
table lookups and additions of $B$-bit strings. A string fits in
one entry since $m\ge B$. Lemmas~\ref{access} and~\ref{failed}
use only boundedly many further operations and readings in terms
of $s$. For large $N$ a row, a coordinate index, a test identifier,
a group index or a word address each fits in one field element.
Each ordinary operation uses a bounded number of field elements
depending only on $s$, so we can first fix $q$ in~\eqref{eqtypes}
for these operations. Evaluating the first form in
Lemma~\ref{failed} then uses the same $q$ inputs, including the
selector. There is no extra argument giving the operation type.

Store the result of each operation in a fresh field, in order of
evaluation, and impose its equation. Once the inputs are fixed
these fields have unique values, by induction in evaluation order.
The requirements on the final bits are additional equations.
The $s$ cylinders take $s(2+(\beta+1)c)$ entries. Range and order
checks take $O_s(c)$ operations, using comparisons of consecutive
indices. Each pair uses $O_s(h)$ entries including its choices,
list positions and intermediate results. The line test and the
free shifts each use only $O_s(h)$ single-symbol lookups because
every cell has an available copy. Therefore the word needs
\[
                       O_s(c+h)<h^2=K
\]
entries for large $h$. The number of equations is also $O_s(c+h)$,
so their indices fit in one field for large $N$. Across all selected
checks the number of coordinates requested at any one vertex is
$O_s(h)<c$, even allowing one more for each same-row pair.
Leave at least one unused entry unrestricted. All bounds here are
uniform in $h$ for sufficiently large $N$ depending on $s,h$.

\step{Order of definition}
Fix the maps used by $U$, including the shift functions, arrows
and lists. Write the equations, fill $\mathsf{Desc}$ with their
syntax as in Lemma~\ref{failed}, and select exactly the words
satisfying every equation. These are the phases. Membership of a
word is now determined without reference to the graph or to the
random batch seeds. A cylinder contains a prescribed seed as an
input field. The set of vertices realizing that field depends on
the batch seeds. The graph is defined by the slots of the selected
words for the given realization.

\begin{lemma}\label{cover}
For every realization of the batch seeds, every $S_\theta$ is a
clique, every $s$-clique lies in some $S_\theta$, and there is at
least one phase.
\end{lemma}
\begin{proof}
\claim{1}
Suppose two vertices of $S_\theta$ share a slot. They are in
different rows. The word $\tau$ of that slot satisfies every reading
in~\eqref{read}, its copies agree, and all its lines pass. Its
inverse images agree and its equations hold. The chamber rule gives
a common slot. Each certificate reads only coordinates and seeds
fixed in its cylinders, so none of the four certificates could
have succeeded for these vertices. This is a contradiction.

\claim{2}
Given an $s$-clique, work first with its actual labels. For each pair
in distinct rows try to recover the array. If this fails, take
certificate~1. Otherwise compare the two inverse images, taking
certificate~2 if they differ. If the recovered word is excluded,
choose any equation it fails for certificate~3. In the remaining
case the two vertices share a chamber of a selected word. Since
they are adjacent, certificate~4 succeeds.

At each vertex record its seed and the coordinates used by the
chosen certificates. Only the short witnesses of failure in
check~1 are needed, regardless of how many entries we inspected
to find them. For each same-row pair choose a coordinate on
which the labels differ and fix it at both vertices. Pad each
list to $c$ coordinates from the actual label, sort it, and
supply the corresponding list positions for all requests.
Inductively, each request returns its original answer, so the
next requested coordinate is unchanged even for adaptive reads.
The checks on a recovered word use symbols determined by the given
labels. In particular, certificate~3 checks a failed equation on those
symbols, independently of the new word being assembled.
We may even set one unused entry to differ from that entry in
all the recovered words, since $N>\binom{s}{2}$. Fill the
intermediate fields in order. All equations hold, so the resulting
phase has the given clique in its special set.

Finally, every row is a clique of size $M\ge s$ for any choice
of phases. Applying Claim~2 to one row proves existence.
\end{proof}

\Needspace{12\baselineskip}
\section{Why mixing phases cannot save a color}\label{sec:count}

It remains to prove the two counting statements in
Proposition~\ref{construction}. We use
\[
                 Q=MN^{-\eps},\qquad \lambda=\frac{\eps}{2D}.
\]
The only random choices still to be made are the independent seeds
of the batches in~\eqref{batch}. We first give a common estimate
for the two arguments. It measures how often a set of names fills
a whole block.

\subsection{One estimate for both sizes of sets}

For $\varnothing\ne A\subseteq\Z$, $z\in A$ and $\alpha\in[p]$, let
$n_\alpha(z,A)$ be the number of members of $A$ in the block of $z$
in direction $\alpha$. We have
\begin{equation}\label{entropy}
   \sum_{\alpha=1}^p\sum_{z\in A}\log\frac{b}{n_\alpha(z,A)}
                          \ \ge\ |A|\log\frac{M}{|A|}.
\end{equation}
Indeed, let $Z=(Z_1,\ldots,Z_p)$ be uniform on $A$, with one
$B$-bit string per direction. Conditional on all other strings
$Z_{-\alpha}$, the string $Z_\alpha$ is uniform on the remaining choices.
Thus its conditional entropy in bits is $\E\log n_\alpha(Z,A)$.
Conditioning reduces entropy, so the chain rule gives
\[
 \sum_{\alpha=1}^p \mathrm H(Z_\alpha\mid Z_{-\alpha})
 \le\sum_{\alpha=1}^p \mathrm H(Z_\alpha\mid Z_1,\ldots,Z_{\alpha-1})
 =\mathrm H(Z)=\log|A|.
\]
This is the lower bound in \cite[Eq.~(2)]{MT}. Subtracting from
$p\log b=\log M$ and multiplying by $|A|$ gives~\eqref{entropy}.

A full block contributes zero. If the left side is small compared to $|A|$,
then $|A|$ is close to $M$. We will also
need the consequence for $|A|\le Q$. For uniform independent
$\alpha\in[p]$ and $z\in A$, the mean of $\log(b/n_\alpha(z,A))$ is at least
\[
            \frac{\eps\log N}{p}=2\lambda B .
\]
The logarithm lies between $0$ and $B$. If it is at least
$\lambda B$ with probability $\pi$, its mean is at most
$\lambda B+\pi B$. Thus
\begin{equation}\label{light}
              \Pr\bigl(n_\alpha(z,A)\le b\,2^{-\lambda B}\bigr)
                         \ge\lambda .
\end{equation}
A block is \emph{light} for $A$ if it contains at most
$b\,2^{-\lambda B}$ elements of $A$.

\subsection{Locating a single phase}

We temporarily use the initial groups from Section~\ref{sec:rows}.
Given a set $\Pcal$ of at most $k$ triples $(\theta,z,g)$ from
arbitrary words, let a triple cover $(i,f_{i\theta}(z))$ if the
initial group of row $i$ in $\theta$ is $g$. Denote the total
number of vertices missed under this rule by $Y(\Pcal)$.
This definition also makes sense for words that fail the equations.
Define the deterministic function $\mu(\Pcal)=\E Y(\Pcal)$
for each fixed index set, before observing the batch seeds.

\begin{lemma}\label{uniform}
With probability tending to one, every collection $\Pcal$ in
Proposition~\ref{construction}\textup{(i)} satisfies
\begin{equation}\label{expected}
                       \mu(\Pcal)\le 2MN^{1-2\eps}.
\end{equation}
\end{lemma}
\begin{proof}
For each fixed collection of triples, $Y(\Pcal)$ is a sum of
independent counts, one per batch. The image block of each name
in each row is fixed, and the image inside that block depends only
on its batch seed. Each count lies between zero and the batch size.
The sum of the squared ranges is at most $FMN$. Hoeffding's
inequality~\cite{Hoe} gives
\[
 \Pr\bigl(|Y(\Pcal)-\mu(\Pcal)|>MN^{1-2\eps}\bigr)
              \le 2\exp\bigl(-2MN^{1-4\eps}/F\bigr).
\]
There are at most $(1+N^KML)^k=\exp(O(M\log N))$ collections,
since $k=O(M)$ for fixed $s,h$. By~\eqref{batch},
$N^{1-4\eps}/(F\log N)\to\infty$, so the deviation bound holds
for all collections at once with probability tending to one.

Now take a collection in~\textup{(i)}. Changing to the initial
groups loses at most one vertex per exceptional row per slot.
Hence by~\eqref{exceptions},
\[
              Y(\Pcal)\le k+k\,O(N^{1-5\eps})=o(MN^{1-2\eps}).
\]
On this simultaneous event we have
$\mu(\Pcal)\le Y(\Pcal)+MN^{1-2\eps}$ even for a collection
chosen from the observed graph. This proves~\eqref{expected}
without conditioning the seed distribution on the choice of slots.
\end{proof}

\Needspace{6\baselineskip}
\begin{lemma}\label{dominant}
With probability tending to one, statement~\textup{(i)} of
Proposition~\ref{construction} holds.
\end{lemma}
\begin{proof}
Assume the conclusion of Lemma~\ref{uniform} and take a collection
as in~\textup{(i)}.

\claim{1}
Let $d_g$ count the slots of group $g$ in the collection. Each of
the $\Omega(N)$ static rows of this group misses at least $M-d_g$
labels under the initial rule. By~\eqref{expected} we have
$d_g\ge M-O(MN^{-2\eps})$. Summing this bound over the other
groups and using $\sum_g d_g\le LM+R$ with $R=o(MN^{-2\eps})$
by~\eqref{R} gives
\begin{equation}\label{dg}
                         d_g=M+O(MN^{-2\eps})
                               \qquad(g\in[L]).
\end{equation}

\claim{2}
Fix $g$. In a static row of this group consider one label block.
Let $n$ be the number of selected slots of group $g$ mapping into
it, and $u$ the expected number of missed labels there. The number
$n$ is fixed before the seeds are chosen. Call a block good if it
receives exactly $b$ slots, all from one word. On every other block
we have
\begin{equation}\label{bad}
                        n\le \max\{b+1,b^2\}\,(2u+n-b).
\end{equation}
Indeed $u\ge\max\{0,b-n\}$, so $2u+n-b\ge |n-b|$. If $n\ne b$,
then $n\le(b+1)|n-b|$. If $n=b$ and two words occur, take a slot
from each. Their images coincide when the difference of their
shifts equals the difference of their free strings. They use the
same uniform seed in this block, so~\eqref{shiftlaw} gives a
collision with probability at least $1/(2b)$. A collision leaves
at least one label uncovered. Thus $u\ge1/(2b)$ and
$b^2(2u+n-b)\ge b=n$, proving~\eqref{bad}.

In each row the sum of $n-b$ over all blocks is $d_g-M$.
Good blocks have $u=0$ and $n=b$ because the $b$ distinct
names of one word fill the corresponding name block. Across the
static rows of group $g$, the sum of $2u+n-b$ is therefore at most
\[
                  2\mu(\Pcal)+N|d_g-M|=O(MN^{1-2\eps})
\]
by~\eqref{expected} and~\eqref{dg}. Since $b$ is fixed, the same
order bounds the sum of $n$ over the other blocks, counting
each occurrence in a row separately.

\claim{3}
Let $A_\theta=\{z:(\theta,z,g)\in\Pcal\}$. In a good block the
contributing word supplies a whole name block, by bijectivity.
Thus if $z\in A_\theta$ and $n_\alpha(z,A_\theta)<b$, its slot maps
to a block counted in Claim~2 in \emph{every} static row of
group $g$ with direction $\alpha$. There are $\Omega(N/\log N)$ such
rows per direction. A slot occurrence in a row specifies $\theta$,
$z$ and that row's direction, so these charges do not overlap.
Each logarithm in~\eqref{entropy} is at most $B$. Hence, summing
over nonempty $A_\theta$, we obtain
\[
 \sum_\theta |A_\theta|\log\frac{M}{|A_\theta|}
    \le \sum_\theta\sum_{\alpha=1}^p\sum_{z\in A_\theta}
            \log\frac{b}{n_\alpha(z,A_\theta)}
    =O(MN^{-2\eps}\log N).
\]
Choose $\theta_g$ maximizing $|A_\theta|$. The first sum is at
least $d_g\log(M/|A_{\theta_g}|)$. Since $\log(1/x)\ge1-x$
for $0<x\le1$, it follows that
$M-|A_{\theta_g}|=O(MN^{-2\eps}\log N)$. Subtracting
$|A_{\theta_g}|$ from $d_g$ and using~\eqref{dg} gives
\begin{equation}\label{leader}
       M-|A_{\theta_g}|+\sum_{\theta\ne\theta_g}|A_\theta|
                               =O(MN^{-2\eps}\log N).
\end{equation}

\claim{4}
Suppose $\theta_g\ne\theta_{g'}$ for distinct $g,g'$. Consider
the mixed rows with initial group $g'$ in $\theta_g$ and $g$ in
$\theta_{g'}$, whose two possible groups are $g,g'$. Neither
of the two large collections in~\eqref{leader} contributes in
these rows. The remaining slots of the two groups together number
$o(M)$. Thus each of $\Omega(N/\log N)$ rows misses at least
$M/2$ labels, contrary to~\eqref{expected}.

The common word is a selected phase since it supplies slots of
$\Pcal$. Summing~\eqref{leader} over the fixed number $L$ of
groups gives at most $Q=MN^{-\eps}$ missing slots for large $N$.
\end{proof}

\subsection{The last missing colors}

To prove~\textup{(ii)}, count witnesses only in light blocks.
Since $D=\Theta_s(h^2)$, $L=O_s(h^{3s/2})$, $\lambda=\eps/(2D)$
and $B=h^3$, the product $\lambda B$ grows linearly in $h$ for
fixed $s$. We can therefore take $h$ large enough that
\begin{equation}\label{small}
                    2\cdot 2^{-\lambda B}+2^{-h}
                              \le \frac{\lambda}{4L}.
\end{equation}

\begin{lemma}\label{missing}
With probability tending to one, statement~\textup{(ii)} of
Proposition~\ref{construction} holds.
\end{lemma}
\begin{proof}
Fix a word $\theta$, an integer $1\le d\le Q$, a list $\W$ from
Lemma~\ref{lists}, and a set $A$ of names with $d/L\le |A|\le d$.
Fix also at most $d$ competing chambers $(\tau,z)$ with $\tau\ne\theta$.
We allow all candidate words. Write $w=|\W|=p\lceil N^\eps\rceil$.
We will show that
more than $d$ of the vertices
\begin{equation}\label{targets}
              (i,f_{i\theta}(y)),\qquad i\in\W,\quad y\in A,
\end{equation}
are outside the competing chambers, simultaneously for all choices.
These $w|A|$ vertices are distinct by bijectivity in each row.

\Needspace{10\baselineskip}
\claim{1}
In each row count only the names $y\in A$ in light blocks for
its direction. The list has equally many rows in every direction,
so~\eqref{light} counts at least $\lambda w|A|$ vertices in total.
For one competing chamber in one row, its image block is fixed.
If the preimage block under $\theta$ is light, at most
$b\,2^{-\lambda B}$ differences of the shifts can make its vertex
coincide with a counted vertex. Indeed, each name of $A$ in that
block specifies one possible difference of free strings.
The two shifts use the same uniform seed there. By~\eqref{shiftlaw}
and~\eqref{small} the hit probability is at most $\lambda/(4L)$.
If the preimage block is not light, no counted vertex can be hit.
This is a bound for each competitor separately. The hit events
in a block need not be independent.

Let $X$ be the number of counted vertices still uncovered. Each
competing chamber covers at most one vertex per row, so
\[
             \E X\ge \lambda w|A|-\frac{\lambda wd}{4L}
                        \ge \frac34\lambda w|A|.
\]

\Needspace{21\baselineskip}
\claim{2}
The image blocks of the counted vertices are fixed. Within a batch,
coverage depends only on that batch's seed. Its contribution to $X$
ranges from zero to at most the number of counted vertices mapped
there. These bounds are deterministic since the image blocks are
fixed. They sum to at most $w|A|$, and each is at most $F$,
so the sum of their squares is at most $Fw|A|$. By independence
between batches and Hoeffding's inequality,
\[
          \Pr\left(X\le\tfrac12\lambda w|A|\right)
                  \le \exp\left(-\frac{\lambda^2w|A|}{8F}\right).
\]
The threshold on the left exceeds $d$ for large $N$ since
$w\ge N^\eps$ and $|A|\ge d/L$. For fixed $d$ the number of
choices is at most
\[
 N^K\left(\sum_{j=1}^s\binom Nj L|\T|^j\right)
       (1+M)^d(1+N^K M)^d=\exp(O(d\log N)).
\]
The factors count the word, a possible list, the set of names
and the competing chamber indices, with padding for sets of size
less than $d$. By~\eqref{batch} the total
failure probability is at most
\[
                \sum_{d\ge1}
                 \exp\left(O(d\log N)
                        -\frac{\lambda^2 N^\eps d}{8LF}\right)
                                  =o(1).
\]
Indeed $N^\eps/(F\log N)\to\infty$, so the ratio of the bounding
geometric series tends to zero. This includes $d=1$.

Among any $d$ missing slots of $\theta$, one group has at least
$d/L$ of them. Take $A$ to be their names and $\W$ to be that
group's designated list. The vertices in~\eqref{targets} are
witnesses of missing slots, proving~\textup{(ii)}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{construction}]
Fix $s$, take $h$ sufficiently large for the word layout and
\eqref{small}, and then take $N$ sufficiently large. Fix the
shift functions and the arrow system by Lemmas~\ref{seed}
and~\ref{lists}, and form the equations. For these fixed data
the two failure probabilities in Lemmas~\ref{dominant}
and~\ref{missing} sum to $o(1)$. Hence some single choice of all
batch seeds satisfies both conclusions.
Lemma~\ref{girth} gives the incidence girth. The cylinder counts
in~\eqref{R} and Lemma~\ref{cover} give the required cliques, and
Lemmas~\ref{lists} and~\ref{adj} give the witnesses.
Finally $1\le P\le N^K$ and $D=\beta\ell>K$, so $M=N^D>s(P+1)$
and $LM+R>2s+1$ for large $N$. This verifies all the requirements.
\end{proof}

\clearpage
\pdfbookmark[1]{Declaration of generative AI use}{ai-declaration}
\section*{Declaration of generative AI use}

Generative AI tools were used to assist in exploring proof strategies,
simplifying proofs, and~drafting and revising this manuscript.

\pdfbookmark[1]{References}{references}

\end{document}